\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,fancyhdr,tikz}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=teal!60!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdfauthor={David Ganz},pdftitle={The residual entropy curve of union-closed families},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{\mathcal A}
\newcommand{\T}{\mathcal T}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\ee}{\mathrm e}
\allowdisplaybreaks[1]
\title{\vspace{-1.6em}The residual entropy curve of union-closed families}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle\vspace{-1.3em}
\begin{abstract}
Choose a uniform member of a union-closed family of size $m$ and reveal all coordinates of frequency at most $u$. We determine the minimum remaining entropy, normalized by $\log m$, through an exact integer multiplicity formula. As $m$ tends to infinity these minima converge uniformly in $u$ to one minus the supremum of normalized entropy over arbitrary laws on union-closed alphabets with frequency cap $u$. The same limit holds on ground sets of size at most $g(m)\log m$ for any $g(m)\to\infty$.

Integrating a differential inequality of Long and constructing integer lifts of Hamming balls, we show that Frankl's conjecture is equivalent to a sharp asymptotic for the minimum remaining entropy at $u=1/2-\delta$. In nats this minimum is asymptotic to $(2/\log 2)\delta^2\log m$ whenever $\delta\to0$ and $\delta^2\log m\to\infty$. Under Frankl we classify equality at the first positive entropy bound for each parity. We give bounds at the opposite endpoint using the higher-order binary entropy inequality of Ho.
\end{abstract}
\tableofcontents

\section{Introduction}
A union-closed family is a collection $\F$ of distinct subsets of a finite set $V$ such that $A\cup B\in\F$ whenever $A,B\in\F$. We allow the empty member. Let $X$ be uniform on $\F$, where $m=|\F|\ge2$. Write $p_i=\Prob(i\in X)$ and
\[
 J_u=\{i\in V:p_i>u\},\qquad
 H_u(\F)=H(X\cap J_u\mid X\setminus J_u),\qquad 0\le u\le1 .
\]
All logarithms are natural. The observable $X\setminus J_u$ records exactly the coordinates of frequency at most $u$. A fibre of size $b$ contributes $(b/m)\log b$ to $H_u$. In particular,
\begin{equation}\label{eq:chain}
 H_u(\F)=\log m-H(X\setminus J_u).
\end{equation}
The threshold convention matters even for $\{\varnothing,\{1\}\}$.

Put
\[
 R_m(u)=\min_{|\F|=m}\frac{H_u(\F)}{\log m},\qquad
 R(u)=\inf_{m\ge2}R_m(u),\qquad
 c=\inf_{\F:\,|\F|\ge2}\max_i p_i .
\]
Extrema over families require union closure. Deleting unused elements and merging equal incidence columns preserves distinctness of rows, union closure and both entropies in \eqref{eq:chain}. There are at most $2^m$ distinct columns, so the minimum exists. The same values hold when distinct ground elements must have distinct incidence columns, the separating case. A chain gives a family at every size.

Frankl's conjecture is $c=1/2$. The upper bound follows from the two-member example. For a survey see Bruhn and Schaudt \cite{BS}. The entropy method of Gilmer \cite{Gilmer} proves $c>0$. Long \cite[Theorem~1]{Long} determined the threshold for positivity of $R$, proving
\[
 (c-u)^2\le R(u)\le 1-u/c\quad(0\le u\le c),\qquad
 R(u)=0\quad(c\le u\le1).
\]
There is a gap between quadratic and linear behavior from below. There is also the question of how much one loses by prescribing the exact number of rows.

\subsection{Results}
Call a nonempty finite union-closed family $S$ an alphabet. For a probability law $P$ on $S$ let $p_i(P)=\sum_{A\ni i}P(A)$. Define
\begin{equation}\label{eq:E}
 E(u)=\sup_{S,P}\frac{H(P)}{\log |S|},
 \qquad |S|\ge2,\quad p_i(P)\le u\text{ for all }i .
\end{equation}
The denominator counts even rows of probability zero. For instance, the union of two positive-mass rows might have probability zero.

\begin{theorem}[Exact sizes and arbitrary laws]\label{th:main}
Uniformly for $0\le u\le1$,
\[
 \lim_{m\to\infty}R_m(u)=R(u)=1-E(u).
\]
For any function $g(m)\to\infty$ the same uniform limit holds if the minimum at size $m$ is restricted to separating families on at most $g(m)\log m$ points. The function $R$ is continuous on $[0,1]$.
\end{theorem}

The finite version in Theorem~\ref{th:int} uses positive integer weights on at most $m$ rows. The weights must sum to exactly $m$, every union must occur, and no observed coordinate may cross the cap. We give a quantitative construction for a fixed alphabet in Theorem~\ref{th:lift}.

\begin{theorem}[The half-frequency window]\label{th:half}
The following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Frankl's conjecture holds.
\item $R(1/2-\delta)\sim (2/\log 2)\delta^2$ as $\delta\downarrow0$.
\item For every positive sequence $\delta_m\to0$ with $\delta_m^2\log m\to\infty$,
\[
 \min_{|\F|=m} H_{1/2-\delta_m}(\F)
 \sim \frac{2}{\log 2}\,\delta_m^2\log m .
\]
\end{enumerate}
\end{theorem}

If Frankl fails, $R$ vanishes on a left neighborhood of $1/2$, and the minima in \textup{(iii)} stay bounded for every such sequence. The estimates do not decide which alternative holds.

Write $h(t)=-t\log t-(1-t)\log(1-t)$, using $0\log0=0$. For $q=1-c$ and $z=1-u$ we obtain
\begin{equation}\label{eq:boundintro}
 R(u)\ \ge\ \log(1/z)\int_q^z\frac{1-q/t}{t\log^2(1/t)}\,dt
 \ >\ (c-u)^2 \qquad(0<u<c).
\end{equation}
Near zero the entropy \emph{revealed} has a different scale:
\begin{equation}\label{eq:small}
 \frac{h(u)}{\log2}\ \le\ 1-R(u)\ \le\big(\ee+o(1)\big)u\log(1/u)
 \qquad(u\downarrow0).
\end{equation}
The leading constants in \eqref{eq:small} differ. Theorem~\ref{th:small} gives a finite-order bound before optimization.

\subsection{Relation to earlier work}

Das and Wu \cite{DW} study frequencies further down the ordered list. In \cite{Ganz} the present author studied the conditional entropy after revealing low-frequency coordinates and obtained bounds involving chain lengths. Long \cite{Long} related the normalized quantity to the true constant $c$ using a trace comparison attributed there to J.~Nistal and a random marking argument. We give the details of those inputs in Section~\ref{sec:long}. Our use of Long's differential inequality keeps its full integrating factor. The resulting local coefficient matches the one-bit construction if $c=1/2$. Establishing the same coefficient at moving thresholds requires a finite-size argument.

For the other endpoint we use unions of independent samples. Chase and Lovett \cite{CL} and Sawin \cite{Sawin} developed the two-sample method, in which a binary entropy inequality of Boppana \cite{Boppana} plays a central role. Coupled sampling and further bounds on the universal frequency appear in \cite{Sawin,Cambie,Costa}. We do not need the best numerical estimate for $c$. Yuster \cite{Yuster} studied higher unions, Wakhare \cite{Wakhare} investigated the associated entropy inequalities, and Ho \cite{Ho} proved the general power inequality used below. Jahangiri \cite{Tilt} varies the law by changing the mass of a pivot fibre. The optimization in \eqref{eq:E} permits all probability laws and charges for the size of the entire ambient family.

\section{The exact finite problem}

\begin{theorem}[Integer multiplicities]\label{th:int}
For each $m\ge2$ and $0\le u\le1$,
\[
 \log m\cdot R_m(u)=
 \min_{S,b}\frac1m\sum_{A\in S}b_A\log b_A ,
\]
where $S$ is an alphabet, possibly a singleton, and
\[
 b_A\in\mathbb Z_{\ge1},\qquad
 \sum_{A\in S}b_A=m,\qquad
 \sum_{A\ni i}b_A\le mu\quad\text{for each ground element }i.
\]
Equivalently $(1-R_m(u))\log m$ is the largest entropy of the law $b/m$ under these constraints.
\end{theorem}

\begin{proof}
Project the family onto the revealed coordinates. The image is union-closed because projection commutes with unions. The multiplicities of the rows are feasible, and the conditional entropy equals the proposed objective.

Conversely, use pairwise disjoint new blocks $D_A$ of sizes $b_A-1$ and put $D=\bigcup_A D_A$. Order each block and let $D_A(j)$ be its initial segment of length $j$. Use the rows
\[
 A\cup(D\setminus D_A)\cup D_A(j),\qquad A\in S,\quad 0\le j\le b_A-1 .
\]
Over a fixed $A$ these form a chain. Two rows over different old sets have union equal to the row with full new block over their union. This proves closure. There are exactly $m$ distinct rows. Every old coordinate is revealed. Revealing any new coordinates can only lower the entropy remaining, which proves the other inequality. Existence follows from the first direction applied to a minimizing family and the second direction applied to all feasible weights.
\end{proof}

\begin{example}
Take the full square on two elements, and weights $(4,2,1,1)$ in the order $00,10,01,11$. The old frequencies are $3/8$ and $1/4$. At cap $3/8$ the construction gives the array below. The last four columns have frequency at least $5/8$, so exactly the first two are revealed. The entropy left is $(5/4)\log 2$.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.52cm,y=.38cm]
\foreach \i/\s in {1/{0,0,0,0,0,1},2/{0,0,1,0,0,1},3/{0,0,1,1,0,1},4/{0,0,1,1,1,1},5/{1,0,1,1,1,0},6/{1,0,1,1,1,1},7/{0,1,1,1,1,1},8/{1,1,1,1,1,1}}{
 \foreach \a [count=\j] in \s {

 \ifnum\a=1
 \ifnum\j<3 \fill[teal!80!black] (\j,-\i) rectangle +(.9,.89);
 \else \fill[blue!42!black] (\j,-\i) rectangle +(.9,.89);\fi
 \else\fill[black!7] (\j,-\i) rectangle +(.9,.89);\fi}}
\draw (2.95,0)--(2.95,-8.1);
\draw (5.95,0)--(5.95,-8.1);
\node at (1.95,.65){$S$};
\node at (4.45,.65){$D_{00}$};
\node at (6.45,.65){$D_{10}$};
\foreach \i/\a in {2.05/00,5.05/10,6.55/01,7.55/11}{\node[anchor=west] at (7.2,-\i){$\a$};}
\end{tikzpicture}
\caption{An integer lift. Dark cells are ones. Each group varies in a private block, so a union between groups fills all private blocks.}
\end{figure}

\section{Lifting an arbitrary law at every large size}\label{sec:lift}

\begin{theorem}\label{th:lift}
For $N\ge2$ there is a constant $C_N$ such that every alphabet $S$ of size $N$ and every law $P$ on $S$ with $p_i(P)\le u$ satisfy
\[
 (1-R_m(u))\log m\ \ge\
 \frac{H(P)}{\log N}\log m-C_N\log(2+\log m)
\]
for all $m\ge2$. The same error bound holds uniformly in the cap and the law.
\end{theorem}

\begin{proof}
We work for sufficiently large $m$ depending only on $N$. Write $L=\log m$. Take
\[
 n=\left\lfloor\frac{L-(N+5)\log L}{\log N}\right\rfloor.
\]
On $n$ disjoint copies of the original ground set take words from $S\cup\{\varnothing\}$. If $\varnothing\notin S$ allow at most $N$ occurrences of this extra symbol. The resulting alphabet $B$ is union-closed since two words can have an empty union at a position only if both entries there are empty. Counting positions of the extra symbol gives
\[
 |B|\le\sum_{j=0}^{N}\binom nj N^{n-j}
 =O_N(n^N N^n)=O_N(mL^{-5}).
\]
This is why we can use an empty symbol even when it was unavailable in the original family.

Give every nonempty $A\in S$ exactly $\lfloor(n-1)P(A)\rfloor$ positions, filling the remaining positions with the empty symbol. If $S$ omits that symbol, fewer than $N+1$ positions remain. Write $Q$ for the empirical law and $\T$ for the set of words with these counts. The uniform law on $\T$ has marginal $Q$ at every position. Its frequencies are at most $(1-1/n)u$. By the multinomial formula,
\begin{equation}\label{eq:type}
 \log|\T|=nH(Q)+O_N(\log n)=nH(P)+O_N(\log n).
\end{equation}
For the first equality use $\log j!=j\log j-j+O(\log(j+2))$, including $j=0$. For the second, each probability changes by $O_N(1/n)$, and the modulus of continuity of $-x\log x$ at that scale is $O_N((\log n)/n)$ by integration of its derivative.

Start with weight one on every word of $B$. Divide $m-|B|$ additional units as evenly as possible among $\T$. The resulting law contains the uniform law on $\T$ as a mixture component of weight at least $1-(|B|+|\T|)/m$. In particular the exceptional weight $\eta$ is $O_N(L^{-5})$. If $u\ge1/n$ then $\eta\le u/n$ for all sufficiently large $m$, so every frequency is at most $u$. Concavity of entropy and Theorem~\ref{th:int} give
\[
 (1-R_m(u))L\ge (1-\eta)\log|\T|
 \ge L H(P)/\log N-O_N(\log L).
\]
If $u<1/n$, each nonempty row has probability at most $u$ since it contains some element. Thus the total mass off the empty row is at most $N/n$. For large $n$ the entropy is at most $h(N/n)+(N/n)\log N=O_N((\log n)/n)$. The asserted lower bound now follows from nonnegativity, increasing the constant if necessary. Finitely many smaller sizes are covered by the trivial bound $H(P)\le\log N$.
\end{proof}

\begin{corollary}\label{cor:point}
For each $u$ one has $R_m(u)\to R(u)=1-E(u)$.
\end{corollary}
\begin{proof}
The projection in \eqref{eq:chain} is supported on an alphabet of size at most $m$ and obeys the caps. If the alphabet is a singleton the projected entropy vanishes. Otherwise its entropy is at most $E(u)\log m$. This proves $R_m(u)\ge1-E(u)$ at every size. Apply Theorem~\ref{th:lift} with a fixed feasible law, pass to the limit superior, and take the supremum over the laws.
\end{proof}

\subsection{Changing the cap and the number of columns}
The supremum in \eqref{eq:E} is unchanged if we insist on $\varnothing\in S$. Indeed take the product law on $S^k$ with disjoint ground sets, then adjoin the empty word with mass zero if necessary. Entropy becomes $kH(P)$ and the denominator increases from $k\log N$ by at most $N^{-k}$. Consequently, for $0<v<u\le1$, mixing a law with the point mass on the empty set gives
\begin{equation}\label{eq:cont}
 (v/u)E(u)\le E(v)\le E(u).
\end{equation}
This gives continuity away from zero. At zero $E(0)=0$. The continuity at zero follows from Theorem~\ref{th:small} below, which uses only Corollary~\ref{cor:point} and the binary power inequality.

\begin{lemma}[Filling a remainder]\label{lem:pad}
Suppose a family $\A$ has $a\ge2$ rows on $d$ points and a specified projection with entropy $H$ and maximum projected frequency at most $v<u$. For all sufficiently large $m$ there is a family on $O_{\A,u-v}(\log m)$ points with exactly $m$ rows and
\[
 (1-R_m(u))\log m\ \ge\ H(\text{revealed projection of this family})
 \ \ge\ \frac{H}{\log a}\log m-O_{\A,u-v}(\log\log m).
\]
\end{lemma}
\begin{proof}
Take $K=\lceil\log m\rceil$, so $1/K<u-v$ for large $m$. Put $n=\lfloor\log_a(m/K)\rfloor$, $b=\lfloor m/a^n\rfloor$ and $r=m-ba^n$. Thus $K\le b<aK$ and $0\le r<a^n$. Use the disjoint product of $\A^n$ and a chain of size $b$. Add $r$ rows containing every product coordinate, a fresh marker and a member of a union-closed family of size $r$ on fresh points. The product rows contain none of the fresh points. This gives union closure, also when $r=0$ by omitting the added part. For $r>0$ take the $r$ largest binary integers on $\lceil\log_2 r\rceil$ bits, identified with their supports. Bitwise union cannot decrease the integer, so the family is closed. The column count is as claimed.

The specified projections in the $n$ factors now have frequencies at most $v+r/m\le v+1/K<u$. Their joint entropy is at least $(1-r/m)nH$. Since $r/m\le1/K$ and $n=(\log m-\log K)/\log a+O(1)$, this gives the estimate. The chain uses at most $aK$ coordinates.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:main}, subject to Theorem~\ref{th:small}]
For $u>0$ choose $v<u$ with $E(v)$ arbitrarily close to $E(u)$ by \eqref{eq:cont}. Corollary~\ref{cor:point} gives a fixed family whose revealed projection at $v$ has entropy fraction arbitrarily close to $E(v)$. Apply Lemma~\ref{lem:pad} and merge duplicate columns. The column budget eventually suffices, giving pointwise convergence for the restricted minima. At zero every family has residual fraction one.

For either sequence of minima the functions are nonincreasing in $u$. Partition $[0,1]$ into finitely many intervals on which the continuous limit oscillates by less than $\eps$. Once the error at each endpoint is at most $\eps$, monotonicity bounds the error everywhere by $2\eps$. This proves uniformity.
\end{proof}

\begin{proposition}\label{prop:super}
For fixed $v>c$ there is a constant $C_v$ such that $\log m\cdot R_m(u)\le C_v$ whenever $u\ge v$.
\end{proposition}
\begin{proof}
Choose a family of size $a\ge2$ with maximum frequency $p<v$ and an integer $K$ such that $(1+1/K)p\le v$. For $m\ge aK$ put $n=\lfloor\log_a(m/K)\rfloor$. On its $n$th power distribute $m$ units as evenly as possible, with weights $b$ or $b+1$ for $b=\lfloor m/a^n\rfloor\ge K$. Frequencies are at most $(1+1/b)p$. Theorem~\ref{th:int} bounds the residual entropy by $\log(b+1)\le\log(aK+1)$. Enlarge the constant for smaller sizes.
\end{proof}

\section{The small-frequency endpoint}\label{sec:small}

\begin{theorem}\label{th:small}
For $k\ge2$ an integer, let $\alpha_k>0$ solve $\alpha_k(1+\alpha_k)^{k-1}=1$. For $0\le u<1$ one has
\[
 \frac{h(u)}{\log 2}\le E(u)\le\min\{1,\alpha_k(1-u)^{1-k}\}.
\]
In particular \eqref{eq:small} holds, and $E$ is continuous at zero.
\end{theorem}

\begin{proof}
A single bit of bias $u$ proves the lower bound. Ho's power inequality \cite{Ho} gives
\[
 \alpha_k h(x^k)\ge x^{k-1}h(x)\qquad(0\le x\le1).
\]
Here is a short verification using Ho's symmetric function. Put
\[
 U(x)=\frac{\log x\log(1-x)}{h(x)},\qquad
 Q(x)=\frac{x^{k-1}h(x)}{h(x^k)}\qquad(0<x<1).
\]
Observe that
\[
 \frac1{U(x)}=\int_0^1\left(x^t+(1-x)^t\right)\,dt
\]
is strictly concave and symmetric, so $U$ is strictly decreasing on $(0,1/2]$ and symmetric. The identity $xh'(x)=h(x)+\log(1-x)$ gives
\[
 \frac{xQ'(x)}{Q(x)}=\frac{U(x)-U(x^k)}{\log x}.
\]
Since $x^k<x$, the derivative is positive for $x^k<1-x$ and negative for $x^k>1-x$. Thus $Q$ is maximized at the unique root of $x^k=1-x$, where $Q(x)=x^{k-1}=\alpha_k$. This proves the scalar inequality, including the endpoints by continuity.

For the reduction to distinct inputs, consider the function $G(t)=\ee^t h(\ee^{-t})$. It is concave for $t\ge0$. Indeed for $t>0$, putting $x=\ee^{-t}$ yields
\[
 G''(t)=\frac{-\log(1-x)}{x}-\frac1{1-x}\le0.
\]
Apply concavity at $t_j=-\log x_j$ and then Ho's inequality at the geometric mean of $x_1,\ldots,x_k$. Multiplying the resulting bound for $k^{-1}\sum_j h(x_j)/x_j$ by $\prod_j x_j$ gives
\begin{equation}\label{eq:multi}
 h\Big(\prod_jx_j\Big)\ \ge\
 \frac{1}{k\alpha_k}\sum_{j=1}^k h(x_j)\prod_{\ell\ne j}x_\ell .
\end{equation}
Zero entries follow by continuity.

For independent $Y^1,\ldots,Y^k$ of law $P$ on $S$, let $Z=\bigcup_jY^j$. Expose coordinates in a fixed order. Conditional on all input histories before coordinate $i$, the input bits are independent and have conditional absence probabilities $x_j$. Each $x_j$ is a function only of the history of the $j$th sample. Thus the conditional entropy of the output bit, averaged over histories, is at least
\[
 \alpha_k^{-1}(1-p_i(P))^{k-1} H(Y^1_i\mid Y^1_{<i})
\]
by \eqref{eq:multi} and independence across samples. Conditioning only on the previous output bits gives at least this much entropy. Sum over coordinates. Union closure implies
\[
 \log |S|\ge H(Z)\ge \alpha_k^{-1}(1-u)^{k-1}H(P).
\]
This proves the finite-order estimate.

Finally $\alpha_k\sim(\log k)/k$. For each fixed $a>0$, substitution of $x=a(\log k)/k$ gives
\[
 \log\big(x(1+x)^{k-1}\big)=(a-1)\log k+\log\log k+\log a+o(1).
\]
Taking $a$ on either side of one proves the claim by monotonicity. Choose $k=\lfloor1/u\rfloor$ as $u\downarrow0$ to get \eqref{eq:small}.
\end{proof}

The case $k=2$ also gives $c\ge(3-\sqrt5)/2$ directly by using a uniform law. We will only use $0<c\le1/2$.

\section{The comparison and marking inequalities}\label{sec:long}

We now give the two inputs to \eqref{eq:boundintro}. The comparison below is Long's version of the trace comparison of Nistal \cite[Lemma~2]{Long}. The permutation construction also appears in \cite[Lemma~2]{LongEq}. We use Long's account for the attribution to Nistal. The marking inequality is \cite[equation~(3)]{Long}. We include proofs to specify the normalizations and remove any dependence on unpublished notes.

\begin{lemma}[Trace comparison]\label{lem:trace}
Let $\A$ be a random nonempty union-closed subfamily of an alphabet $S$ of size $N\ge2$. Draw $Y$ uniformly in $\A$ conditional on $\A$. With $p=\max_i\Prob(i\in Y)$ and $M=\E\log|\A|$,
\[
 (1-p)M\le (1-c)\log N .
\]
\end{lemma}
\begin{proof}
Assume $M>0$ and rational probabilities. Write $L=\log N$ and fix a rational $0<r<M/L$. Retain $\A$ with probability $r$ and otherwise use the singleton containing the top element $\bigcup S$. Write this new experiment as a uniform list $A_1,\ldots,A_t$, with exactly $rt$ entries designated as retained. The mean log size is $rM$. Choose any $s\ge2$ indices uniformly without replacement. The log size of the collection of unions obtained by taking one row from each chosen family is at most $L$ and vanishes if any chosen entry is a replacement. Its expectation is thus at most $r^2L$, using just the first two choices.

Use a separate copy of the ground set for each permutation $\sigma$ of $[t]$. For $j\in[t]$ form the product $B_j=\prod_\sigma A_{\sigma(j)}$. On $a$ copies of this whole space put $C_j=B_j^a$. For every nonempty $I\subseteq[t]$ let $C_I^*$ consist of the unions of one row from each $C_j$ with $j\in I$. The family $\bigcup_I C_I^*$ is union-closed since repeated choices with the same index combine within $C_j$. All $C_j$ have size $D=\exp(a\,t!\,rM)$, whereas
\[
 |C_I^*|\le\exp(a\,t!\,r^2L)=o(D)\qquad(|I|\ge2).
\]
Indeed the union choices factor over the coordinate blocks, where permutation averaging gives exactly the sampling without replacement just considered. Also $C_i\cap C_j\subseteq C_{\{i,j\}}^*$ for distinct indices.

The size of the whole family is $tD+o(D)$. Counting any column with multiplicity over the $C_j$ incurs an error $o(D)$ uniformly in the column since $t$ is fixed. At a fixed permutation block each list entry is used once. The maximum frequency therefore tends to $1-r+rp$, taking the ground set to be $\bigcup S$. By definition of $c$ this is at least $c$. Let $r\uparrow M/L$. Arbitrary laws follow by continuity on the finite simplex, and $M=0$ is immediate.
\end{proof}

\begin{lemma}[Long's differential inequality]\label{lem:long}
Assume $\varnothing\in S$, $|S|=N\ge2$, $L=\log N$. Set
\[
 D(z)=1-\frac{1}{L}\max_{P:\,p_i(P)\le1-z}H(P),\qquad q=1-c .
\]
Then $D$ is convex and nonnegative, and at every differentiability point $0<z<1$ one has
\begin{equation}\label{eq:long}
 D(z)+z\log(1/z)D'(z)\ge1-q/z.
\end{equation}
\end{lemma}
\begin{proof}
Mixtures of feasible laws and concavity of entropy give convexity. A maximizing law exists by compactness. For nonnegative weights $t_i$ minimize
\[
 \log Z(t)+(1-z)\sum_i t_i,\qquad
 Z(t)=\sum_{A\in S}\exp\left(-\sum_{i\in A}t_i\right).
\]
The empty set contributes one to $Z$, so a minimum exists. The law of $Y$ with probabilities proportional to these exponentials has $p_i\le1-z$, with equality whenever $t_i>0$, by the one-sided coordinate derivatives. Nonnegativity of relative entropy against this law bounds the entropy of any feasible law by the displayed minimum. The law of $Y$ attains it. Keeping the minimizing weights fixed at other caps gives an affine lower support to $D$, whence $LD'(z)=\sum_i t_i$ at a differentiability point.

Mark each absent coordinate independently given $Y$, with marking probability $1-\ee^{-t_i}$. Denote the set of marks by $K$. For a fixed possible mark set $B$, the joint probability of $Y=A,K=B$ vanishes if $A\cap B\ne\varnothing$. Otherwise it equals
\[
 \frac{1}{Z(t)}\exp\left(-\sum_{i\notin B}t_i\right)
 \prod_{i\in B}(1-\ee^{-t_i}).
\]
It is constant on the subfamily avoiding $B$, which is union-closed. Lemma~\ref{lem:trace} gives $zH(Y\mid K)\le qL$.

Subadditivity of entropy and conditional independence give
\[
 I(Y;K)=H(K)-H(K\mid Y)
 \le \sum_i \big[H(K_i)-H(K_i\mid Y_i)\big].
\]
The term for a positive weight $t$ is $g(t)=h(z(1-\ee^{-t}))-zh(1-\ee^{-t})$. It vanishes at zero, and for $t>0$
\[
 g'(t)=z\ee^{-t}\log\big(1+\ee^t(1-z)/z\big)\le z\log(1/z)
\]
by concavity of the logarithm with mixing weight $\ee^{-t}$. Zero weights send no information. Adding the conditional entropy bound gives
$H(Y)\le qL/z+z\log(1/z)\sum_i t_i$, as required.
\end{proof}

\section{Integration at the true threshold}\label{sec:integrate}

\begin{theorem}\label{th:intbound}
For $0<u<c$ the strict improvement \eqref{eq:boundintro} holds. At the left of the true threshold,
\[
 \liminf_{\delta\downarrow0}
 \frac{R(c-\delta)}{\delta^2}\ \ge\
 \frac{1}{2(1-c)^2\log(1/(1-c))}.
\]
\end{theorem}
\begin{proof}
Set $a(z)=\log(1/z)$ and apply Lemma~\ref{lem:long}. On $q<z<1$,
\[
 \left(\frac{D}{a}\right)'=\frac{D+zaD'}{za^2}
 \ \ge\ \frac{1-q/z}{za^2}
\]
almost everywhere. Convexity gives absolute continuity on compact subintervals of $(0,1)$. Integrate from $q$ and discard $D(q)/a(q)\ge0$. The bound is independent of $S$, so it survives the infimum over alphabets containing the empty set. This infimum of $D(z)$ equals $R(1-z)$ by Corollary~\ref{cor:point} and the product argument preceding \eqref{eq:cont}.

For $f(z)=(z-q)^2$, the inequality $f+za f'<1-q/z$ is equivalent on this interval to
\[
 z(z-q)+2z^2\log(1/z)<1.
\]
The left hand side is at most $z^2(1-2\log z)$, strictly increasing to one for $0<z<1$. Integrating the resulting strict inequality for $(f/a)'$ proves the second part of \eqref{eq:boundintro}. Finally, at $t=q+s$ the integrand in \eqref{eq:boundintro} is
$s/(q^2 a(q)^2)+O_q(s^2)$. Multiplication by $a(q+\delta)$ after integration proves the asserted coefficient.
\end{proof}

\begin{corollary}\label{cor:frankl}
If $c=1/2$, then
\[
 R(1/2-\delta)=\frac{2}{\log 2}\delta^2+O(\delta^3).
\]
Conversely, positivity of $R(1/2-\delta)$ for arbitrarily small positive $\delta$ implies $c=1/2$.
\end{corollary}
\begin{proof}
The preceding proof gives the lower bound including the cubic remainder. The law of one bit gives $R(u)\le1-h(u)/\log2$. Taylor expansion yields
$h(1/2-\delta)=\log2-2\delta^2+O(\delta^4)$. The converse follows from Proposition~\ref{prop:super}.
\end{proof}

\section{Thresholds moving with the family size}

The error term in Theorem~\ref{th:lift} may exceed the proposed main term when $\delta^2\log m$ diverges slowly. A single type of binary words has a logarithmic entropy cost even at the central layer. We instead use a whole lower tail of the cube and charge for the full cube according to the distance from the middle.

\begin{lemma}[A Hamming ball estimate]\label{lem:ball}
There is an absolute constant $C$ such that for $n\ge1$ and $0\le d\le1/4$ the ball
$B=\{x\in\{0,1\}^n: |x|\le n(1/2-d)\}$ satisfies
\[
 \log|B|\ge n h(1/2-d)-\log(1+d\sqrt n)-C.
\]
\end{lemma}
\begin{proof}
Set $k=\lfloor n(1/2-d)\rfloor$. For all sufficiently large $n$, Stirling's inequalities and the bounded derivative of $h$ on $[1/5,1/2]$ give
\[
 \binom nk\ge c_0 n^{-1/2}\exp(nh(1/2-d))
\]
for an absolute $c_0>0$. Put $J=\lfloor\sqrt n/(1+d\sqrt n)\rfloor$. For $0\le j\le J$,
\[
 \log\frac{\binom nk}{\binom n{k-j}}
 =\sum_{i=0}^{j-1}\log\left(1+\frac{n-2k+2i+1}{k-i}\right)
 \le C_1\left(jd+\frac{j+j^2}{n}\right)\le C_2 .
\]
Here $k-i\ge n/8$ for sufficiently large $n$. Summation over these $J+1$ layers proves the bound. A larger constant covers the finitely many remaining $n$.
\end{proof}

\begin{theorem}[Uniform upper bound near one half]\label{th:finite}
There exists an absolute constant $C$ such that for $0\le\delta\le1/8$ and $m\ge2$,
\begin{equation}\label{eq:finite}
 \log m\cdot R_m(1/2-\delta)
 \le \left(1-\frac{h(1/2-\delta)}{\log2}\right)\log m
       + C\log(2+\delta^2\log m).
\end{equation}
\end{theorem}

\begin{proof}
Write $L=\log m$ and $w=\delta^2L$. For all sufficiently large $m$, uniformly in this range of $\delta$, put
\[
 n=\left\lfloor\log_2\frac{m}{8(1+w)}\right\rfloor\ge1,\qquad
 \lambda=\frac{2^n}{m},\qquad
 d=\frac{\delta}{1-2\lambda}.
\]
Thus $\lambda\le1/(8(1+w))$ and $d\le1/6$. Use the entire cube as the alphabet in Theorem~\ref{th:int}. Give each word weight one and divide $m-2^n$ additional units as evenly as possible over the ball in Lemma~\ref{lem:ball}. The balanced integer division leaves fewer than $|B|$ units after giving all ball words an equal number. Write $r$ for this remainder. Give one extra unit to each of the first $r$ words of the \emph{whole cube} in binary integer order and put $\rho=r/m\le\lambda$.

The law is now a mixture of the uniform cube, the uniform ball, and the uniform initial segment, with weights $\lambda,1-\lambda-\rho,\rho$. Omit the last component if $r=0$. Every coordinate in the initial segment has frequency at most $1/2$, since clearing a given one-bit injects the words containing that bit into the words missing it. In the ball all frequencies are equal and at most $1/2-d$ by the weight cutoff. Hence all frequencies in our law are at most
\[
 \tfrac12-(1-\lambda-\rho)d\le\tfrac12-\delta.
\]
This treatment of the remainder controls both its bias and its entropy.

Let $P$ be the weighted law. By concavity of entropy,
\[
 n\log2-H(P)
 \le (1-\lambda-\rho)(n\log2-\log|B|)
      +\rho\log(\lambda/\rho).
\]
The last term is at most $\lambda/\ee$, with the value zero at zero. Set $b(x)=\log2-h(1/2-x)$. Since $b'(x)=O(x)$ on $[0,1/4]$,
\[
 n\big(b(d)-b(\delta)\big)=O(n\lambda\delta^2)=O(1).
\]
Also $\log(1+d\sqrt n)=O(\log(2+w))$ and $L-n\log2=O(\log(2+w))$. Lemma~\ref{lem:ball} and Theorem~\ref{th:int} now give
\[
 L R_m(1/2-\delta)\le L-H(P)
 \le n b(\delta)+O(\log(2+w))
 \le L b(\delta)/\log2+O(\log(2+w)).
\]
Small values of $m$ are covered by increasing $C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:half}]
The first two statements are equivalent by Corollary~\ref{cor:frankl}. Suppose $c=1/2$. Since $R_m\ge R$, the same corollary and Theorem~\ref{th:finite} give, for small $\delta>0$,
\[
 \frac{2w}{\log2}-O(\delta w)
 \ \le\ L R_m(1/2-\delta)\
 \le\ \frac{2w}{\log2}+O\big(\delta^2w+\log(2+w)\big),
 \quad L=\log m,\quad w=\delta^2L.
\]
This implies \textup{(iii)} throughout the indicated regime. If $c<1/2$, fix $c<v<1/2$. Eventually $1/2-\delta_m\ge v$, so Proposition~\ref{prop:super} bounds the minimum by a constant even as $w\to\infty$. This contradicts \textup{(iii)}.
\end{proof}

\begin{corollary}
Assume Frankl's conjecture. For each fixed $t>0$ the minimum unnormalized entropy at $u_m=1/2-t/\sqrt{\log m}$ satisfies
\[
 \frac{2t^2}{\log2}
 \le\liminf_{m\to\infty}\log m\cdot R_m(u_m)
 \le\limsup_{m\to\infty}\log m\cdot R_m(u_m)
 \le\frac{2t^2}{\log2}+C\log(2+t^2)
\]
with an absolute $C$.
\end{corollary}
\begin{proof}
Apply the same bounds with $w=t^2$ fixed and let $m$ tend to infinity.
\end{proof}

\section{The first positive values at finite size}

The integer formulation detects a different phenomenon when the cap is within order $1/m$ of one half. The following result uses the equality theorem of Long \cite[Theorem~1]{LongEq}. Its assumption is exactly Frankl's conjecture.

\begin{theorem}[Parity and the equality cases]\label{th:parity}
Assume Frankl's conjecture. Let $m\ge3$ and $0\le u<1/2$. Put $d=1$ for odd $m$ and $d=2$ for even $m$. Then
\[
 m\log m\cdot R_m(u)\ \ge\ (d+1)\log(d+1).
\]
Equality holds if and only if $m=2^k+d$ for some $k\ge1$ and
$u\ge 2^{k-1}/m$. In every equality case the revealed alphabet, after removing unused and repeated columns, is the full $k$-cube. The empty row has multiplicity $d+1$ and every other row occurs once.
\end{theorem}

\begin{proof}
Take the projection of a minimizing family and denote its size by $N$. If $N\ge2$, Frankl applied to the projected alphabet with \emph{uniform} weights gives a column with at least $N/2$ ones. Restoring positive integer multiplicities never decreases their count. Since every revealed count is strictly less than $m/2$, it is at most $(m-d)/2$, whence $N\le m-d$. This also holds when $N=1$.

For every integer $b\ge1$ one has $b\log b\ge 2(b-1)\log2$ by convexity and the secant through one and two. If $N<m-d$, the objective multiplied by $m$ is at least
\[
 2(m-N)\log2\ge2(d+1)\log2>(d+1)\log(d+1).
\]
If $N=m-d$, then $N\ge2$. No unweighted column count exceeds $N/2$. By Long's equality theorem the reduced alphabet is a power set, since its maximum uniform frequency is exactly one half. Every used column already has $N/2$ ones before restoring the extra copies, so all extra copies lie on the empty row. The threshold must allow those $N/2$ ones. This proves necessity and the stated value.

Conversely, on the $k$-cube give the empty row weight $d+1$ and all other rows weight one. These weights are feasible at the indicated caps. Theorem~\ref{th:int} and the lower bound prove equality.
\end{proof}

For instance, at $m=2^k+1$ there is an interval of width $1/(2m)$ immediately below one half on which the conditional minimum is exactly $2\log 2/m$ under Frankl. At $m=2^k+2$ the corresponding width is $1/m$ and the minimum is $3\log 3/m$.

\begin{corollary}
Each parity separately gives a criterion for Frankl's conjecture. It suffices that the lower bound of Theorem~\ref{th:parity} hold for all sufficiently large $m$ of that parity and all $u<1/2$.
\end{corollary}
\begin{proof}
If Frankl fails, choose a counterexample of size $a$ with maximum frequency $p<1/2$. Its disjoint powers have size $a^n$ and the same maximum frequency. To attain a desired parity, use this power when the parity agrees. Otherwise adjoin a fresh element and a single new row containing it and every old element. The new family is union-closed, and every frequency is at most $(pa^n+1)/(a^n+1)<1/2$ for large $n$. In both cases one can reveal all coordinates at some cap below one half, contradicting the bound.
\end{proof}

\section{Questions about the curve}

The exact integer formulation separates two questions. First, can the one-bit lower bound $E(u)\ge h(u)/\log 2$ be an equality throughout $0<u<1/2$? This would imply Frankl's conjecture, since a counterexample gives $E(u)=1$ at some $u<1/2$. The coefficient in Theorem~\ref{th:half} tests only the approach to one half. At the other end, determining the limit of $E(u)/(u\log(1/u))$ would already narrow the gap in \eqref{eq:small}.

Second, the Hamming ball construction spends $O(\log(2+w))$ nats in passing to exact integer weights. What is the optimal error at fixed $w$? The integer constraint matters even at $u=1/2$. For $m=2^n$ the full cube gives zero residual entropy. One can ask whether the size dependence disappears at $u=1/2-t/\sqrt{\log m}$ for fixed $t>0$.

\paragraph{Provenance.}
The text was primarily generated by AI. AI assistance was used in developing proofs, checking arguments, preparing the figure and locating references. The arguments have not been formally verified.

\end{document}